\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyvrb}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbb{I}}
\newcommand{\R}{\mathbb{R}}
\title{Sharp contrast--conservation tradeoff for local effects\\in the open transverse-field Ising chain}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com} \quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{Revision 3 (author metadata and disclosure update) -- 27 December 2026}
\begin{document}
\maketitle

\begin{abstract}
The ordered open transverse-field Ising chain admits exponentially localized edge Majoranas with exponentially small energy-commutator norm. We ask whether an arbitrary, possibly nonlinear, positive effect on the first \(k\) physical spins can improve on the best linear Majorana effect when required to distinguish the two coherent superpositions of the actual lowest even and odd eigenstates. The answer is negative. A stationary-state anticommutator projection exactly preserves signed event-probability contrast, preserves physical support and contracts both the effect-ball bound and the operator-norm conservation defect. This gives an exact real \(k\)-dimensional convex optimization at every finite chain length \(n\ge k\). At fixed \(r=h/J\in(0,1)\) and fixed target contrast \(c\in(0,1)\), taking \(n\to\infty\) before \(k\to\infty\), the minimum defect is \(Jc(1-r^2)r^k(1+o(1))\), with an explicit exact thermodynamic formula for all sufficiently large \(k\). The coefficient improves on simple geometric truncation of the edge mode. Along the near-critical path \(r_n=e^{-b/n}\) with fixed \(b>0\) and \(k_n/n\to a\in(0,1)\), the actual doublet mode instead converges to the lowest Robin--Dirichlet mode on the unit interval. The maximum contrast converges to its prefix \(L^2\) norm \(m\), and for each fixed \(0<c<m\) the minimum defect is \(J/n\) times a sharp positive continuum frontier. A scalar resolvent gives both its inactive and active norm-ball branches. At the actual finite maximum contrast the defect instead has order \(J/\sqrt n\) with an explicit coefficient. For each fixed \(z\ge0\), the deficit \(z/n\) from the true finite maximum \(m_n\) has the sharp cost \(J F(z)/\sqrt n\) to leading order, where \(F(z)\) is an explicit positive half-line coefficient. The unique geometric deficit minimizes the discrete limiting norm-ball problem, and projected optimal deficits converge strongly in the full half-line \(\ell^2\) norm. The interior law is uniform only on compact contrast subsets for fixed scaling parameters. We separately establish that the exact proper-prefix-support commutant is scalar. The result is an effect-constrained operator-norm theorem in a free spin chain, not a claim of an exactly conserving measurement instrument or a general interacting-chain theorem.
\end{abstract}

\section{Introduction}

Boundary Majorana modes and opposite-parity low-energy states in ordered one-dimensional systems are familiar from free-fermion solutions of the Ising chain and related superconducting wires \cite{Pfeuty1970,Kitaev2001}. Strong zero modes (SZMs) extend the pairing phenomenon to the full spectrum, with an operator that approximately commutes with the Hamiltonian and changes a symmetry sector \cite{Fendley2016}. The geometric Ising edge mode is a standard exactly tractable example, and its near conservation underlies long-lived boundary-spin coherence \cite{Kemp2017}. The commutant-algebra approach further relates such operators to exact symmetries of bond generators and to spectra of sums of squared commutator superoperators \cite{MoudgalyaMotrunich2026}.

Here we examine a different optimization. An effect is a positive contraction, and its operational contrast is a difference of two event probabilities. We prescribe a nonzero contrast between coherent superpositions of the actual lowest states in opposite parity sectors and minimize the operator norm of the commutator with the full Hamiltonian under a physical support restriction. A geometric SZM supplies an upper bound, but it does not exclude a better arbitrary correlated effect involving high-degree spin strings. Even the exact free single-particle spectrum is not by itself a converse over such effects.

The central result is an exact reduction from all physical positive effects to linear left-edge Majorana combinations. The reduction uses stationarity in the actual finite-chain ground state, not a tracial projection that might discard the target matrix element. In particular, it does not assume that the effect is Gaussian. The resulting convex problem identifies the sharp cost at fixed contrast, not just the exponential localization length. We also distinguish the quantitative result from the elementary statement that strictly proper-prefix-supported exactly conserved operators must be scalar.

A second regime tests the nonuniformity of the ordered-phase
answer when the localization length grows with the entire chain:
\(r_n=e^{-b/n}\) and \(k_n/n\to a\in(0,1)\).
The open Ising spectral crossover in this window is known
\cite{CampostriniPelissettoVicari2014}, but it does not fix the
contrast accessible within a prefix or the optimal constrained
effect. Section~\ref{sec:nearcritical} proves a joint
moving-support continuum limit for the exact arbitrary-effect
frontier, including the actual maximal contrast, the
norm-ball-active branch, and the distinct finite-maximum
scaling. The fixed-field result remains an ordered-limits
theorem; the near-critical result is not obtained by
substituting a varying field into that theorem.

Section~\ref{sec:endpointlayer} resolves the discrete layer
just below the actual finite maximum, at contrast \(m_n-z/n\)
for each fixed \(z\ge0\). The true finite positivity ball fixes
the half-line deficit budget, and the support cut fixes the
boundary residual. We obtain its explicit sharp coefficient,
unique geometric deficit, exact finite-contrast recovery, and
strong convergence of projected optimizers. The large-\(z\)
consequence takes the fixed-\(z\) limit first; no uniform
arbitrary-path crossover is asserted.

\section{Model and main theorem}
\label{sec:model}

Let \(J>0\), \(h=Jr\), \(0<r<1\), and \(n\ge1\). On the physical Hilbert space \((\mathbb C^2)^{\otimes n}\), use Pauli matrices \(X_j,Y_j,Z_j\) and the open-chain Hamiltonian and parity
\begin{equation}
 H_n=-J\sum_{j=1}^{n-1}Z_jZ_{j+1}-h\sum_{j=1}^n X_j,\qquad
 P_n=\prod_{j=1}^n X_j .
 \label{eq:H}
\end{equation}
Write \(e_n,o_n\) for the actual lowest normalized even and odd parity eigenvectors. Their relative phase is fixed by \(\langle e_n|Z_1|o_n\rangle>0\) real; existence and uniqueness of this choice are established below. Define
\begin{equation}
 |\pm\rangle=(|e_n\rangle\pm |o_n\rangle)/\sqrt2,\qquad
 \rho_\pm=|\pm\rangle\langle\pm|,\qquad
 \Delta\rho=\rho_+-\rho_-=|e_n\rangle\langle o_n|+|o_n\rangle\langle e_n|.
 \label{eq:states}
\end{equation}
An admitted binary event is any \(0\le M\le\one\) supported on the first \(k\) physical spins (\(1\le k\le n\)), tensored with identity on the rest. The complementary event is \(\one-M\). The signed contrast \(\Tr(M\Delta\rho)\) is the difference of probabilities for the same event, not the difference of expectations of \(2M-\one\). The calibrated conservation defect is \(\norm{[H_n,M]}\), the full operator norm. For \(c\ge0\) write
\begin{equation}
 \varepsilon_{n,k}(c)=\inf\{\norm{[H_n,M]}:0\le M\le\one,\;
 \supp M\subseteq[1,k],\; |\Tr M\Delta\rho|\ge c\},
 \label{eq:cost}
\end{equation}
where an empty feasible set has infimum \(+\infty\). This definition concerns a single effect. It stipulates no ancilla, energy reference, control sequence, postselection or measurement instrument. A defect bound is a mathematical constraint on an observable, not an assertion about how to implement its readout.

For \(m\ge1\) let \(T_m=rI_m-S_m\), where \((S_m)_{j,j+1}=1\) and all other entries vanish. Let \(u^{(n)}\) be the positive unit right singular vector of \(T_n\) for its least singular value \(s_n>0\). Set \(q=u^{(n)}_{[1,k]}\).

\begin{theorem}[Exact arbitrary-effect frontier]
\label{thm:finite}
For every \(n\ge k\ge1\) the minimum in \eqref{eq:cost} is exactly
\begin{equation}
 \boxed{\varepsilon_{n,k}(c)=2J\min_{\substack{f\in\R^k,\ \norm{f}_2\le1/2\\
                                   2|\ip{q}{f}|\ge c}}
                       \norm{T_k f}_2.}
 \label{eq:convex}
\end{equation}
The minimum over an empty set is again \(+\infty\). The largest feasible contrast is \(\norm{q}_2\); each feasible effect has a linear Majorana replacement with the same signed contrast and no larger conservation defect. For full support, \(0\le c\le1\) gives \(\varepsilon_{n,n}(c)=Jc s_n\).
\end{theorem}

\begin{theorem}[Thermodynamic sharp coefficient]
\label{thm:limit}
For every fixed \(r,c\in(0,1)\) there is a \(K(r,c)\) such that for \(k\ge K(r,c)\), the limit \(\varepsilon_k(c)=\lim_{n\to\infty}\varepsilon_{n,k}(c)\) exists and
\begin{equation}
 \varepsilon_k(c)=\frac{Jc}{\norm{\beta^{(k)}}_2},\qquad
 \beta_l^{(k)}=\frac{r^{-l}(1-r^{2l})}{\sqrt{1-r^2}},\quad
 1\le l\le k .
 \label{eq:betalim}
\end{equation}
In particular,
\begin{equation}
 \boxed{\lim_{k\to\infty}\frac{\varepsilon_k(c)}{Jcr^k}=1-r^2.}
 \label{eq:sharp}
\end{equation}
The limits are ordered as written. There is no claim of uniformity as \(r\to0,1\) or \(c\to1\).
\end{theorem}

\section{The actual finite-chain lowest doublet}
\label{sec:doublet}

Introduce physical Jordan--Wigner Majoranas
\begin{equation}
 a_j=\left(\prod_{i<j}X_i\right)Z_j,\qquad
 b_j=\left(\prod_{i<j}X_i\right)Y_j.
 \label{eq:majorana}
\end{equation}
They are Hermitian and odd under \(P_n\). At equal sites \(Z_jY_j=-iX_j\), and across sites \(Y_j X_j=-i Z_j\); hence \(ia_jb_j=X_j\), \(ib_ja_{j+1}=Z_jZ_{j+1}\). The prefix strings enforce
\(\{a_j,a_l\}=\{b_j,b_l\}=2\delta_{jl}\one\) and \(\{a_j,b_l\}=0\).
With \(a_{n+1}=0\) the Hamiltonian is exactly
\begin{equation}
 H_n=-iJ\sum_{j=1}^n(r a_j-a_{j+1})b_j.
 \label{eq:quadratic}
\end{equation}
For real vectors \(x,y\) write \(A(x)=\sum_jx_ja_j,\ B(y)=\sum_jy_jb_j\).
The squares are \(\norm{x}_2^2\one,\norm{y}_2^2\one\); their operator norms are the Euclidean norms. Direct CAR commutation gives
\begin{equation}
 [H_n,A(x)]=2iJ B(T_nx),\qquad
 [H_n,b_j]=-2iJ(r a_j-a_{j+1}).
 \label{eq:comm}
\end{equation}
The orientation is upper bidiagonal: the \(j\)th output coefficient is \(r x_j-x_{j+1}\). For \(x\) zero beyond \(k\), the commutator of \(A(x)\) has support at most \(k\), with norm \(2J\norm{T_kx_{[1,k]}}_2\). A general physical effect need not have this property.

\begin{lemma}[Finite energies, parity and phase]
\label{lem:finite}
The ground state is \(e_n\), the even state. The unique lowest odd state in the chosen relative phase is \(o_n=A(u^{(n)})e_n\). Its energy is \(E_{e_n}+2Js_n\).
\end{lemma}

\begin{proof}
Take a real singular value decomposition \(T_n=V\,\mathrm{diag}(s_l)\,U^\mathsf{T}\) with all \(s_l>0\) since \(\det T_n=r^n\). Define \(A_l=\sum_j U_{jl}a_j\) and \(B_l=\sum_j V_{jl}b_j\); these transformed operators satisfy the same CAR. Equation \eqref{eq:quadratic} becomes \(H_n=-J\sum_l s_l Q_l\), where \(Q_l=iA_lB_l\) are commuting Hermitian involutions. All sign assignments occur once: the product projectors \(2^{-n}\prod_l(\one+\sigma_lQ_l)\), \(\sigma_l=\pm1\), have trace one, since every nonempty product of \(Q_l\)'s is a nonidentity Clifford monomial of even degree and trace zero. Thus the ground has all signs positive. \(A_l\) flips just \(Q_l\), raising the energy by \(2Js_l\) from that ground, and is parity odd.

In the \(Z\)-basis the off-diagonal entries of \(H_n\) on the single-spin-flip graph are all \(-h\), and this graph is connected. Perron--Frobenius applied to a large scalar shift minus \(H_n\) gives a unique strictly positive real ground vector. \(P_n\) permutes this basis and commutes with \(H_n\); the positive vector is invariant and therefore even.

For \(n\ge2\), \(T_n^\mathsf{T}T_n\) has diagonal \(r^2,1+r^2,\ldots,1+r^2\) and consecutive off-diagonals \(-r\). The same shifted-matrix argument gives its simple minimum and strictly positive real unit eigenvector \(u^{(n)}\); the statement is trivial for \(n=1\). Because every excitation costs a positive singular value and an odd number of flips is required for odd parity, the lowest odd state is exactly the unique flip of the least singular value. Finally, the CAR imply
\(\operatorname{Re}\langle e_n|a_1 A(u^{(n)})|e_n\rangle=u_1^{(n)}>0\).
Both \(a_j\) and \(e_n\) can be real, and \(a_1=Z_1\), so the matrix element itself is positive real.
\end{proof}

\begin{lemma}[Uniform second singular value and edge limit]
\label{lem:edge}
For \(n\ge2\), the second smallest singular value of \(T_n\) is at least \(1-r\). After zero-extension,
\begin{equation}
 u^{(n)}\longrightarrow u\quad\text{in }\ell^2(\mathbb N),\qquad
 u_j=\sqrt{1-r^2}\,r^{j-1}.
 \label{eq:u}
\end{equation}
\end{lemma}
\begin{proof}
The trailing \((n-1)\)-dimensional principal block of \(T_n^\mathsf{T}T_n\) is bounded below by \((1-r)^2I\), from \(2|x_jx_{j+1}|\le |x_j|^2+|x_{j+1}|^2\). Interlacing bounds the second smallest eigenvalue of the original matrix by the same constant. Let the positive normalized trial vector be \(w_j=\gamma_n r^{j-1}\), with \(\gamma_n=\sqrt{(1-r^2)/(1-r^{2n})}\). Its residual is \(\norm{T_nw}_2=\gamma_n r^n\). Therefore \(s_n\le\gamma_n r^n\), and expansion in singular vectors gives
\begin{equation}
 \norm{w-\ip{u^{(n)}}{w}u^{(n)}}_2\le
 \frac{\gamma_n r^n}{1-r}.
\end{equation}
Since \(\ip{u^{(n)}}{w}>0\), the full distance is bounded by \(\sqrt2\) times this bound. The zero-extended \(w\) converges in \(\ell^2\) to \eqref{eq:u}. This controls the actual finite-chain doublet; the energy splitting is strictly positive at finite \(n\), not replaced by exact degeneracy.
\end{proof}

\section{Exact projection of arbitrary physical effects}
\label{sec:projection}

\begin{proof}[Proof of Theorem \ref{thm:finite}]
Write \(P=P_n\) and \(\omega(D)=\langle e_n|D|e_n\rangle\). For an arbitrary feasible \(M\), consider its odd Hermitian part \(O=(M-PMP)/2\). Conjugation by the on-site parity does not enlarge support. Since the hypotheses differ by an odd operator and both \(M,PMP\) are positive contractions,
\begin{equation}
 \Tr O\Delta\rho=\Tr M\Delta\rho,\qquad
 -\one/2\le O\le\one/2,\qquad
 \norm{[H_n,O]}\le\norm{[H_n,M]} .
 \label{eq:odd}
\end{equation}
The commutator inequality follows by parity invariance of \(H_n\) and the triangle inequality.

Define real coefficients for all sites,
\begin{equation}
 f_j=\frac12\,\omega(\{O,a_j\}).
 \label{eq:proj}
\end{equation}
For \(j>k\), \(a_j=P_{[1,k]}\otimes a'_j\) for an operator on the complement. Because \(O\) is supported on the first \(k\) sites and is odd under \(P_{[1,k]}\), \(\{O,a_j\}=0\) as an operator. Thus \(f_j=0\) beyond \(k\). This is physical-spin support, not merely fermionic coefficient localization.

For any real vector \(x\), the CAR norm and the norm-one state give
\begin{equation}
 |\ip{x}{f}|\le\frac12\norm{\{O,A(x)\}}
 \le\norm{O}\norm{x}_2 .
 \label{eq:dual}
\end{equation}
Real Euclidean duality yields \(\norm{f}_2\le1/2\), so \(L=\one/2+A(f)\) is a physical positive contraction on \([1,k]\). Lemma \ref{lem:finite} implies
\begin{align}
 \Tr M\Delta\rho
 &=2\operatorname{Re}\langle e_n|O|o_n\rangle
 =\omega(\{O,A(u^{(n)})\}) \notag\\
 &=2\ip{q}{f}
 =\Tr L\Delta\rho .
 \label{eq:contrast}
\end{align}
The last equality is exactly the CAR anticommutator for the two linear Majorana sums. In particular, the signed contrast, not simply its magnitude or a lower bound on it, is unchanged.

It remains to show that the linear replacement does not increase the conservation defect. Take \(C=[H_n,O]\), an anti-Hermitian operator, and define
\begin{equation}
 d_j=\frac{1}{2i}\omega(\{C,b_j\}),\qquad 1\le j\le k .
\end{equation}
This vector is real and the same CAR duality argument in the \(b\) sector gives \(\norm{d}_2\le\norm{C}\). Crucially, \(\omega([H_n,D])=0\) for every \(D\) because \(e_n\) is an exact eigenstate. Apply this to \(D=\{O,b_j\}\) and use the commutator Leibniz identity:
\begin{align}
 0&=\omega(\{[H_n,O],b_j\})+\omega(\{O,[H_n,b_j]\}),\\
 2id_j&=2iJ\,\omega(\{O,r a_j-a_{j+1}\})
       =4iJ(r f_j-f_{j+1}).
 \label{eq:stationarity}
\end{align}
At the last support site \(k<n\), the physical string argument gives \(f_{k+1}=0\); at \(k=n\), use \(a_{n+1}=0\). This identity holds although the original \(C\) may extend to site \(k+1\). No boundary component of \(C\) is dropped. Equations \eqref{eq:odd} and \eqref{eq:comm} now show
\begin{equation}
 \norm{[H_n,M]}\ge\norm{C}\ge\norm{d}_2
 =2J\norm{T_kf}_2=\norm{[H_n,L]} .
 \label{eq:contraction}
\end{equation}
This simultaneous contraction of the two relevant norms uses no dimension-dependent factor, Wick approximation or tracial conditional expectation. We assert no completely positive map on the full operator algebra.

Every feasible original effect has the claimed replacement, and every feasible real vector gives an original effect with exactly its displayed cost. Thus \eqref{eq:convex} follows, with the minimum attained whenever its compact feasible set is nonempty. Cauchy--Schwarz gives maximum contrast \(\norm{q}_2\), attained by \(f=q/(2\norm{q}_2)\). For \(c>0\), reversing the sign of \(f\) changes event labels, and scaling down a larger positive contrast gives \(2\ip{q}{f}=c\) without increasing the norm. Accordingly the absolute-value constraint may be replaced by that affine equality for feasible \(c\); this is a convex ball-constrained problem even though the original two-sign feasible set is a union of two pieces.

At full support, \(q=u^{(n)}\) is a unit least singular vector. Every feasible \(f\) has \(\norm{T_nf}_2\ge s_n\norm{f}_2\ge s_n c/2\), and \(f=(c/2)u^{(n)}\) attains equality for \(0\le c\le1\). The answer \(Jc s_n\) is consistent with the direct energy-eigenstate estimate \(\norm{[H_n,M]}\ge |E_o-E_e|\,|\langle e_n|M|o_n\rangle|\ge Jc s_n\).
\end{proof}

\section{Solving the sharp large-support frontier}
\label{sec:sharp}

For finite \(n,k\) write \(\beta_n=T_k^{-\mathsf{T}}q\) and \(z=T_k f\). With positive contrast, \(\ip{\beta_n}{z}=c/2\). Cauchy--Schwarz and invertibility of \(T_k\) give
\begin{equation}
 \varepsilon_{n,k}(c)\ge \frac{Jc}{\norm{\beta_n}_2},\qquad
 z_*=\frac{c\beta_n}{2\norm{\beta_n}_2^2},\qquad
 f_*=T_k^{-1}z_*.
 \label{eq:candidate}
\end{equation}
In the nonempty case this inequality is saturated if and only if the candidate satisfies \(\norm{f_*}_2\le1/2\) (with either choice of contrast sign). If it does not, the ball constraint in \eqref{eq:convex} must be retained; one cannot substitute the unconstrained inverse formula. This is particularly relevant at short support and large prescribed contrast.

\begin{proof}[Proof of Theorem \ref{thm:limit}]
For fixed \(k\), Lemma \ref{lem:edge} gives \(q\to u_{[1,k]}\). The entries of \(T_k^{-1}\) are \(r^{-(l-j+1)}\) for \(l\ge j\), zero otherwise. Thus the limiting dual vector is
\begin{align}
 \beta_l
 &=\sqrt{1-r^2}\sum_{j=1}^l r^{-(l-j+1)}r^{j-1}
 =\frac{r^{-l}(1-r^{2l})}{\sqrt{1-r^2}},
\end{align}
as in \eqref{eq:betalim}. Substituting this into \eqref{eq:candidate} gives the thermodynamic candidate
\begin{equation}
 f^*_{j,k}=\frac{c}{2}\sqrt{1-r^2}\,r^{j-1}
 \frac{\sum_{l=j}^k r^{-2l}(1-r^{2l})}
      {\sum_{l=1}^k r^{-2l}(1-r^{2l})^2}.
 \label{eq:profile}
\end{equation}
The quotient in \eqref{eq:profile} lies between zero and \(1/(1-r^2)\), since \(1-r^{2l}\ge1-r^2\) for \(l\ge1\). For any fixed \(j\), multiply numerator and denominator by \(r^{2k}\) and use \(m=k-l\). Both sums converge to \(\sum_{m\ge0}r^{2m}=1/(1-r^2)\), by the summable majorant \(r^{2m}\), so the quotient tends to one. Extend the profile by zero for \(j>k\). Its geometric majorant is square-summable, and dominated convergence gives \(f^*_{\cdot,k}\to(c/2)u\) in \(\ell^2\). In particular \(\norm{f^*_{\cdot,k}}_2\to c/2<1/2\).

There is therefore a \(K(r,c)\) such that for every \(k\ge K(r,c)\) the limiting candidate is strictly in the ball. Fix such a \(k\). By continuity of \eqref{eq:candidate} in \(q\) at its nonzero limit, the same strict inequality holds for all sufficiently large finite \(n\). The finite-chain cost then equals \(Jc/\norm{\beta_n}_2\); taking \(n\to\infty\) gives \eqref{eq:betalim}. Only after that step do we increase \(k\). The proof does not rely on convergence at short supports exactly at a feasibility threshold. For the smaller range \(c<1-r^2\), the uniform majorant alone guarantees strict legality of the thermodynamic candidate for every \(k\).

Finally,
\begin{equation}
 r^{2k}\norm{\beta^{(k)}}_2^2
 =\frac{1}{1-r^2}\sum_{m=0}^{k-1}r^{2m}
                 (1-r^{2(k-m)})^2
 \longrightarrow \frac{1}{(1-r^2)^2},
\end{equation}
using the summable majorant \(r^{2m}/(1-r^2)\). This proves \eqref{eq:sharp}, including its leading coefficient.
\end{proof}

\subsection{Comparison to geometric truncation}

The normalized geometrically truncated edge mode is
\begin{equation}
 \Psi_k=\frac{\sum_{j=1}^k u_ja_j}{\sqrt{1-r^{2k}}},\qquad
 \Psi_k^2=\one .
\end{equation}
By \eqref{eq:comm}, its commutator norm for \(n\ge k\) is
\(2Jr^k\sqrt{(1-r^2)/(1-r^{2k})}\). In the limit \(n\to\infty\), its actual doublet matrix element approaches \(\sqrt{1-r^{2k}}\). The calibrated effect
\begin{equation}
 M_{\rm trunc}=\frac{\one+t\Psi_k}{2},\qquad
 t=\frac{c}{\sqrt{1-r^{2k}}}
\end{equation}
is feasible in the thermodynamic problem when \(c\le\sqrt{1-r^{2k}}\); at finite \(n\) use the actual overlap, not its limit, to set \(t\). Its limiting defect is \(Jcr^k\sqrt{1-r^2}/(1-r^{2k})\). In the eventual regime of Theorem \ref{thm:limit} the exact frontier satisfies
\begin{equation}
 Jc(1-r^2)r^k\ \le\ \varepsilon_k(c)\
 \le\ \frac{Jc\sqrt{1-r^2}\,r^k}{1-r^{2k}}.
\end{equation}
The left inequality follows by bounding the geometric sum in \(\norm{\beta^{(k)}}_2^2\); the right is the truncated-mode upper bound. The optimal profile \eqref{eq:profile} improves the coefficient relative to the geometric truncation by the factor \(\sqrt{1-r^2}<1\). It distributes the residual over several rows of \(T_k\), rather than concentrating it in the last row. It is still a linear Majorana effect. By Theorem \ref{thm:finite}, nonlinear local effects cannot improve it.

\section{Sharp near-critical frontier at macroscopic prefix support}
\label{sec:nearcritical}

The order of limits in Theorem~\ref{thm:limit} is essential. We now
keep exactly the physical model, target states, effect ball, contrast
and full commutator norm of Section~\ref{sec:model}, but set
\[
 r=r_n=e^{-b/n},\qquad b>0\ \text{fixed},\qquad
 k=k_n,\quad k_n/n\longrightarrow a\in(0,1).
\]
The localization length in lattice units is then \(n/b\).
In this regime the actual finite-chain mode is not the normalized
infinite-chain geometric mode. We derive the sharp cost, including
the active norm constraint, rather than infer it from the spectral gap.

For \(0<d\le1\) define the real form domain and energy
\begin{equation}
 V_d=\{g\in H^1(0,d):g(d)=0\},\qquad
 Dg=g'+bg,\qquad \mathcal E_d(g)=\norm{Dg}_{L^2(0,d)}^2.
 \label{eq:nc-form}
\end{equation}
Write \(L_d\) for its positive selfadjoint operator on \(L^2(0,d)\):
\begin{equation}
 L_d=-\partial_t^2+b^2,\qquad
 \operatorname{Dom}(L_d)=\{g\in H^2(0,d):
 g'(0)+bg(0)=0,\ g(d)=0\}.
 \label{eq:nc-operator}
\end{equation}
The left Robin condition is natural, not an extra constraint on
\(V_d\). Let \(u\) be the positive unit lowest eigenfunction of
\(L_1\), with eigenvalue \(\lambda_0\). Set
\(q=u|_{(0,a)}\), \(m=\norm{q}_{L^2(0,a)}\).
For \(c\ge0\) define
\begin{equation}
 \mathcal F_{b,a}(c)=
 \min_{\substack{g\in V_a,\ \norm{g}_{L^2}\le1\\
                         \ip{q}{g}_{L^2}=c}}\norm{Dg}_{L^2},
 \label{eq:nc-frontier}
\end{equation}
with the empty minimum equal to \(+\infty\).
All continuum inner products below are real \(L^2\) inner products
on the indicated interval.

\begin{theorem}[Macroscopic-prefix near-critical frontier]
\label{thm:nc}
Let \(q_n=u^{(n)}_{[1,k_n]}\), where \(u^{(n)}\) is the actual
positive unit least right singular vector at \(r=r_n\).
The largest finite-chain contrast is exactly \(m_n=\norm{q_n}_2\).
Then \(m_n\to m\in(0,1)\), and for every sequence \(c_n\ge0\)
with \(c_n\to c\in[0,m)\),
\begin{equation}
 \boxed{\lim_{n\to\infty}\frac{n\varepsilon_{n,k_n}(c_n)}{J}
       =\mathcal F_{b,a}(c).}
 \label{eq:nc-limit}
\end{equation}
The minimum in \eqref{eq:nc-frontier} is attained uniquely for
\(0\le c<m\), and is strictly positive for \(c>0\).
Convergence at fixed \(b,a\) and specified \(k_n\) is uniform
on compact contrast subsets of \([0,m)\).
If \(c_n\to c\ge m\), the scaled cost tends to \(+\infty\);
for \(c>m\) there is eventual infeasibility. No finite-feasibility
assertion is made at \(c=m\).
At the actual finite maximum, however, there is the separate law
\begin{equation}
 \boxed{\lim_{n\to\infty}\frac{\sqrt n\,\varepsilon_{n,k_n}(m_n)}{J}
              =\frac{u(a)}{m}>0.}
 \label{eq:nc-endpoint}
\end{equation}
This endpoint law does not specify the rate for other paths
\(c_n\to m\).
\end{theorem}

\subsection{Exact reduction, discretization and boundary conditions}

Theorem~\ref{thm:finite} is an identity at every finite \(n\) and
every \(r\in(0,1)\), and thus applies at \(r_n\) with no uniform
fixed-field approximation. In particular, Lemma~\ref{lem:finite}
gives the even ground state and actual odd state
\(o_n=A(u^{(n)})e_n\), with gap \(2Js_n\), where \(s_n\) is the
least singular value of \(T_n\).

For clarity, the inherited all-effect lower bound uses the
parity-odd part \(O=(M-P_nMP_n)/2\) of an arbitrary physical
positive contraction. It retains signed contrast and satisfies
\(\norm O\le1/2\), \(\norm{[H_n,O]}\le\norm{[H_n,M]}\).
In the stationary ground state \(\omega\), put
\(f_j=\omega(\{O,a_j\})/2\). The physical prefix-parity string
makes \(\{O,a_j\}=0\) for \(j>k\).
CAR duality gives \(\norm f_2\le1/2\) and the contrast is exactly
\(2\ip{q_n}{f}\). Stationarity and \eqref{eq:comm} give
\[
 \frac{1}{2i}\omega(\{[H_n,O],b_j\})
      =2J(r_n f_j-f_{j+1}),\qquad 1\le j\le k,
\]
with zero continuation. The Euclidean norm of these coefficients
is bounded by the original full operator norm
\(\norm{[H_n,O]}\), by the CAR duality in the \(b_j\) sector.
In particular, no part of the physical commutator outside the
prefix is discarded. The replacement \(\one/2+A(f)\) is legal
and achieves exactly the projected cost and contrast.
Complementing the event if necessary and scaling an excess
contrast down to \(c\), we may set \(x=2f\). The exact optimization
is therefore
\begin{equation}
 \frac{n\varepsilon_{n,k}(c)}{J}
 =\min_{\substack{x\in\R^k,\ \norm{x}_2\le1\\ q_n^\mathsf{T}x=c}}
      n\norm{T_kx}_2,qquad M_x=\frac{\one+A(x)}2.
 \label{eq:nc-finite}
\end{equation}
Here \(A(x)\) uses zero continuation, and \(T_k=r_n I_k-S_k\).
The factor of two in the physical excitation gap is not a factor
in the effect cost in \eqref{eq:nc-finite}. The finite maximum
\(m_n\) follows by Cauchy--Schwarz, with projected vector
\(x=q_n/m_n\) for positive maximum contrast.

\begin{lemma}[Moving-interval form convergence]
\label{lem:nc-forms}
For \(l=l_n\le n\) with \(d_n=l/n\to d\in(0,1]\),
let \(x\in\R^l\) and \(x_{l+1}=0\).
Represent \(x\) by the step function \(U_n(x)\) of value
\(\sqrt n x_j\) on \([(j-1)/n,j/n)\), and by the continuous
polygon \(G_n(x)\) with vertex values \(\sqrt n x_j\) at
\((j-1)/n\) and zero at \(d_n\). Extend both by zero to \([0,1]\).
Put \(E_n(x)=n^2\norm{T_lx}_2^2\).
Bounded \(\norm{x}_2\) and \(E_n(x)\) imply subsequential
uniform convergence of the polygons, weak \(H^1\) convergence,
and strong \(L^2\) convergence of both representations to a
zero-extended \(g\in V_d\), with
\(\liminf E_n(x)\ge\mathcal E_d(g)\).
Conversely every \(g\in V_d\) has a recovery sequence with strong
\(L^2\) convergence of the steps and convergence of energy and norm.
\end{lemma}

\begin{proof}
Let \(\delta=1/n\) and \(b_n=n(1-r_n)\to b\).
Cell integration, including the final cell, gives the exact identities
\begin{align}
 \norm{U_n}_2^2&=\norm{x}_2^2,&
 \norm{G_n-U_n}_2^2&=\frac{\delta^2}{3}\norm{G_n'}_2^2,
 \label{eq:nc-interp}\\
 E_n(x)&=\norm{G_n'+b_nU_n}_2^2 .
 \label{eq:nc-energy}
\end{align}
Indeed the constant value of \(G_n'+b_nU_n\) on cell \(j\)
is \(n\sqrt n(x_{j+1}-r_nx_j)\), the negative of the
scaled discrete residual. Hence \(\norm{G_n'}_2\le
\sqrt{E_n(x)}+b_n\norm{x}_2\) and the polygons are bounded
in \(H^1(0,1)\). Their uniform boundedness and uniform
\(1/2\)-H\"older modulus follow by the one-dimensional Sobolev
estimate and Cauchy--Schwarz. Compactness gives the stated
subsequential convergences, including that of the steps by
\eqref{eq:nc-interp}. The limit vanishes for \(t>d\),
and by continuity at \(d\); for \(d=1\) the endpoint condition
follows directly from \(G_n(1)=0\). Weak lower semicontinuity
in \eqref{eq:nc-energy} yields the energy bound, taking a
subsequence realizing the liminf if necessary.

For smooth \(g\) on \([0,d]\) with \(g(d)=0\), transport it to
\([0,d_n]\) by \(g^{[n]}(t)=g(dt/d_n)\) and take
\(x_j=g^{[n]}((j-1)/n)/\sqrt n\).
Uniform continuity on the closed interval gives strong
\(L^2\) convergence of the zero-extended steps.
The polygon derivative is the cell average of the transported
derivative. Uniform continuity of \(g'\), together with
\(d/d_n\to1\) and bounded derivatives on the vanishing-length
symmetric difference of intervals, gives strong \(L^2\)
convergence of the zero-extended derivatives to \(g'\)
(extended by zero). Now \eqref{eq:nc-energy} gives recovery.
Smooth functions with just the right trace fixed to zero are
dense in \(V_d\) in \(H^1\): subtract the right endpoint
value from smooth approximations, using trace continuity.
Taking a diagonal sequence of these smooth recoveries proves
the general statement. No rate of convergence of \(d_n\) is
required.
\end{proof}

We will also use uniform coercivity without the norm ball.
The inverse \(T_l^{-1}\) has entries \(r_n^{-(j-i+1)}\)
for \(j\ge i\), zero otherwise. Its row and column sums are
at most \(ne^b\); hence
\[
 \norm{x}_2\le e^b\sqrt{E_n(x)}.
\]
Continuously, for \(g\in V_d\),
\[
 g(t)=-\int_t^d e^{b(s-t)}Dg(s)\,ds,qquad
 \norm{g}_{2}\le d e^{bd}\norm{Dg}_2 .
\]
Together with \(\norm{g'}_2\le\norm{Dg}_2+b\norm{g}_2\),
this proves closedness, strict positivity and coercivity of the
form, and compactness of the resolvent by the compact embedding
into \(L^2\).
The form is equivalently
\[
 \ip{Dg}{Dv}=\int_0^d(g'v'+b^2gv)\,dt-b g(0)v(0).
\]
Interior distributional tests of its operator equation give
\(-g''+b^2g\in L^2\), hence \(g\in H^2\). Integration by
parts leaves the boundary term \(-(g'(0)+bg(0))v(0)\);
the arbitrary left trace forces the Robin condition in
\eqref{eq:nc-operator}. Conversely that condition and the right
trace suffice. At the discrete level the first diagonal of
\(T_l^\mathsf{T}T_l\) is \(r_n^2\), the others \(1+r_n^2\),
and its off-diagonals are \(-r_n\). Its ghost recurrence uses
\(x_0=x_1/r_n\), \(x_{l+1}=0\), consistent with the negative
left derivative \(-bg(0)\). The proof does not assume convergence
of a ghost derivative or impose a left Dirichlet trace.

\subsection{Actual doublet mode and maximum contrast}

Take \(l=n\) in Lemma~\ref{lem:nc-forms}.
The least continuum Rayleigh value \(\lambda_0>0\) is attained
on the unit sphere of \(V_1\), by coercivity and compactness.
A minimizer can be taken nonnegative: replacing a real profile
by its absolute value leaves its norm and its energy (including
the left boundary term) unchanged. Its eigenfunction equation
and the Robin condition yield strict positivity on \([0,1)\):
an interior zero of a nonnegative solution forces a zero
derivative there, and a zero at 0 also forces a zero derivative
by Robin. Either would imply the zero solution by ODE uniqueness.
The Robin initial condition fixes the derivative from the initial
value, so each eigenspace is at most one-dimensional.

Recovery of the continuum ground mode, normalized to unit
Euclidean norm, bounds \(\limsup n^2s_n^2\le\lambda_0\).
The minimizing discrete positive unit vectors have bounded
energy, and every subsequential limit by Lemma~\ref{lem:nc-forms}
is a nonnegative unit profile with energy no greater than the
liminf. Thus each limit is the unique positive continuum ground
mode. This proves
\begin{equation}
 U_n(u^{(n)})\to u\ \text{in }L^2,\quad
 G_n(u^{(n)})\to u\ \text{uniformly},\qquad
 ns_n\to\sqrt{\lambda_0}.
 \label{eq:nc-mode}
\end{equation}
In particular the physical even--odd gap is
\(2J\sqrt{\lambda_0}/n+o(J/n)\), not a degenerate doublet.

Explicitly \(u=v/\norm{v}_{L^2(0,1)}\), where
\begin{equation}
\begin{array}{c|l|c}
 \text{Range}&v(t)&\lambda_0\\ \hline
 0<b<1 &\sin(p(1-t)),\quad p\cot p=b,\ 0<p<\pi/2
       &b^2+p^2\\
 b=1 &1-t &1\\
 b>1 &\sinh(\kappa(1-t)),\quad \kappa\coth\kappa=b,\ 0<\kappa<b
       &b^2-\kappa^2
\end{array}
 \label{eq:nc-mode-explicit}
\end{equation}
The scalar roots are unique: \(p\cot p\) decreases from 1 to
0 on the indicated interval and \(\kappa\coth\kappa\) increases
from 1 to infinity, as follows from differentiation and
\(\sin(2p)<2p\), \(\sinh(2\kappa)>2\kappa\).
The latter root is less than \(b\) since \(\coth\kappa>1\).
Each positive profile solves both boundary conditions and the
eigenvalue equation, so orthogonality to a distinct positive
ground state would be impossible. This identifies the lowest
mode even in the marginal case \(b=1\), whose eigenvalue is
positive.

The underlying Ising gap crossover is known. In the
open-boundary Ising case of Campostrini, Pelissetto and
Vicari~\cite[Sec.~IV D, Eqs.~(99)--(106)]{CampostriniPelissettoVicari2014},
their secular equation is
\(\sin((L+1)\theta)/\sin(L\theta)=1/g\).
In our notation it also follows from the ghost recurrence above
with right-vanishing profile proportional to
\(\sin((n+1-j)\theta)\) and squared singular value
\(1+r_n^2-2r_n\cos\theta\); imaginary momenta give the
hyperbolic continuation and zero momentum the limiting ratio
\((n+1)/n\). Their \(L=n\), \(g=r_n\), anisotropy \(\gamma=1\)
and scaling variable \(w=L(g-1)\to-b\) give the two roots
in \eqref{eq:nc-mode-explicit}; their leading gap, with our
coupling convention, is the same \(2J\sqrt{\lambda_0}/n\).
We claim neither novelty for this spectral scaling nor their
higher-order finite-size corrections. The form proof above
is included to control the actual right singular profile and its
prefix overlap, not to use the gap as a proxy for the optimum.

In fact the prefix steps for \(q_n\) converge strongly in
\(L^2(0,1)\) to zero-extended \(q\): multiply the full steps
by the indicator of \([0,k_n/n)\), and bound the difference
using \eqref{eq:nc-mode} and the \(L^2\) norm of \(u\) on
the symmetric difference of intervals. Thus \(m_n\to m\).
The explicit limiting maximum is
\begin{equation}
 m^2=\frac{\int_0^a v(t)^2\,dt}{\int_0^1 v(t)^2\,dt}
     =1-\frac{I(1-a)}{I(1)},
 \label{eq:nc-max}
\end{equation}
where
\[
 I(y)=
 \begin{cases}
 y/2-\sin(2py)/(4p),&0<b<1,\\
 y^3/3,&b=1,\\
 \sinh(2\kappa y)/(4\kappa)-y/2,&b>1.
 \end{cases}
\]
Positivity of \(u\) gives \(0<m<1\) and \(q(a)=u(a)>0\).

\subsection{Sharp lower bound and exact-constraint recovery}

\begin{proof}[Proof of Theorem~\ref{thm:nc}]
The feasibility supremum in \(V_a\) on the unit ball is \(m\),
but is not attained: equality in Cauchy--Schwarz would require
\(g=q/m\), whose trace at \(a\) is positive. For any \(c<m\),
density of smooth compactly supported functions in \(L^2(0,a)\)
gives a unit vector of \(V_a\) with overlap greater than \(c\).
Scaling it down gives a profile \(h\) of exact contrast \(c\)
and strictly smaller norm than 1 (take zero at \(c=0\)).
The direct method now gives a minimizer in
\eqref{eq:nc-frontier}: a minimizing sequence has bounded
\(H^1\) norm by coercivity, and strong \(L^2\) convergence
preserves the ball and affine constraint. The weak lower
semicontinuity of the form proves attainment. Strict convexity
of its square follows from injectivity of \(D\), giving uniqueness.
For \(c>0\), \(\norm{g}_2\ge c/m\) and coercivity give positive cost.

For the discrete lower bound, suppose a subsequence of exact
scaled minima in \eqref{eq:nc-finite} is bounded. For each finite
value choose a minimizing vector in the compact feasible ball.
Apply Lemma~\ref{lem:nc-forms} with \(l=k_n\).
Its limit \(g\in V_a\) satisfies \(\norm g_2\le1\) and
\(\ip{q}{g}=c\) by strong convergence of the steps and prefix
forcing. Thus the liminf is at least \(\mathcal F_{b,a}(c)\).
If \(c\ge m\), there can be no bounded subsequence, by the
trace obstruction or Cauchy--Schwarz. In particular this
argument covers infeasible values (cost \(+\infty\)).
For \(c>m\), \(m_n\to m\) gives eventual infeasibility.
The lower bound applies to every physical effect by the exact
reduction, not just to a chosen linear trial profile.

For recovery at \(0<c<m\), denote the continuum optimum by
\(g_c\). For fixed \(0<\eta\le1\), use the strict profile \(h\)
at the same contrast to set
\[
 g_\eta=(1-\eta)g_c+\eta h.
\]
Then \(\ip{q}{g_\eta}=c\) and \(\norm{g_\eta}_2<1\), even
if \(g_c\) lies exactly on the ball. Lemma~\ref{lem:nc-forms}
gives vectors \(y_n\) at the moving support with step limit
\(g_\eta\), convergent norms and energies, and
\(q_n^\mathsf{T}y_n\to c\). Enforce the actual discrete
constraint exactly by
\[
 x_n=\frac{c_n}{q_n^\mathsf{T}y_n}y_n .
\]
The factor tends to one, so the strict norm slack makes these
vectors legal eventually. Their costs tend to
\(\norm{Dg_\eta}_2\). Taking the limsup and then
\(\eta\downarrow0\) proves \eqref{eq:nc-limit}.
Sampling an active minimizer and adjusting its contrast without
first introducing slack would not ensure positivity of the
effect. For \(c_n\to0\), recover a single smooth vector with
positive overlap and multiply by \(c_n/(q_n^\mathsf{T}y_n)\);
the resulting norm and cost tend to zero.

Continuity of \(\mathcal F_{b,a}\) on \([0,m)\) follows by the
same compactness and strict-slack argument on the fixed
continuum interval: for contrasts tending to \(c>0\), scale
\(g_\eta\) by their ratio to \(c\) and then let \(\eta\downarrow0\);
at zero scale a fixed positive-overlap vector. The lower bound
is the preceding direct-method argument with varying contrast.
On a compact contrast subset of \([0,m)\), any failure of
uniform convergence would give offending contrasts with a
convergent subsequence, contradicting \eqref{eq:nc-limit} and
continuity. Similarly a bounded sequence of continuum costs
with contrast tending to \(m\) would contradict the right trace,
so \(\mathcal F_{b,a}(c)\to+\infty\) as \(c\uparrow m\).

At the actual finite maximum, the sole positive-contrast
projected vector is \(x=q_n/m_n\). The exact finite expression is
\begin{equation}
 \frac{\varepsilon_{n,k}(m_n)^2}{J^2}
 =\frac{1}{m_n^2}\left[
 \sum_{j=1}^{k-1}(r_nu_j^{(n)}-u_{j+1}^{(n)})^2
       +r_n^2(u_k^{(n)})^2\right].
 \label{eq:nc-edge-exact}
\end{equation}
The sum is bounded by \(s_n^2=O(n^{-2})\). The final term is
not the full-chain residual; the prefix must end at zero.
Uniform convergence in \eqref{eq:nc-mode} yields
\(\sqrt n u_k^{(n)}=G_n(u^{(n)})((k-1)/n)\to u(a)>0\).
This proves \eqref{eq:nc-endpoint} and completes the theorem.
\end{proof}

\subsection{Scalar solution of the ball-constrained frontier}

For \(\mu\ge0\) put
\begin{equation}
 w_\mu=(L_a+\mu)^{-1}q,\quad
 A_\mu=\ip{q}{w_\mu},\quad B_\mu=\norm{w_\mu}_2^2,quad
 C_\mu=\frac{A_\mu}{\sqrt{B_\mu}}.
 \label{eq:nc-resolvent}
\end{equation}
The strict positivity of \(L_a\) gives \(A_\mu,B_\mu>0\).

\begin{proposition}[Inactive and active branches]
\label{prop:nc-branches}
There is a strict threshold \(c_*=C_0\in(0,m)\).
For \(0\le c\le c_*\), set \(\mu=0\); for \(c_*<c<m\),
let \(\mu>0\) be the unique root of \(C_\mu=c\).
The optimum and sharp cost are
\begin{equation}
 \boxed{g_c=\frac{c}{A_\mu}w_\mu,\qquad
 \mathcal F_{b,a}(c)=\frac{c}{A_\mu}\sqrt{A_\mu-\mu B_\mu}.}
 \label{eq:nc-solution}
\end{equation}
In particular the inactive branch is linear,
\(\mathcal F_{b,a}(c)=c/\sqrt{A_0}\). The ball binds with
zero multiplier at \(c_*\), and above \(c_*\) it binds with
positive multiplier and strictly larger cost than the linear
formula. Equivalently, for \(0\le c<m\),
\begin{equation}
 \mathcal F_{b,a}(c)^2
   =\sup_{\mu\ge0}\{c^2/A_\mu-\mu\}.
 \label{eq:nc-dual}
\end{equation}
\end{proposition}

\begin{proof}
For every \(g\in V_a\) of contrast \(c\), the weak resolvent
equation gives
\[
 c=\ip{Dw_\mu}{Dg}+\mu\ip{w_\mu}{g}.
\]
The Cauchy--Schwarz inequality for the coercive bilinear
form of \(L_a+\mu\) yields
\[
 \mathcal E_a(g)+\mu\norm g_2^2\ge c^2/A_\mu,qquad
 \mathcal E_a(g)\ge c^2/A_\mu-\mu
 \quad(\norm g_2\le1).
\]
For \(c>0\), equality in the first bound requires
\(g=c w_\mu/A_\mu\), of norm \(c/C_\mu\). For \(\mu=0\)
it is feasible exactly when \(c\le C_0\).
Since \(w_0(a)=0\) whereas \(q(a)>0\), strict
Cauchy--Schwarz gives \(0<C_0<m\).

In the compact-resolvent eigenbasis of \(L_a\), denote
the eigenvalues by \(\nu_j>0\) and components of \(q\)
by \(q_j\). We have
\[
 A_\mu=\sum_j\frac{|q_j|^2}{\nu_j+\mu},\quad
 B_\mu=\sum_j\frac{|q_j|^2}{(\nu_j+\mu)^2},\quad
 R_\mu=\sum_j\frac{|q_j|^2}{(\nu_j+\mu)^3}.
\]
Since \(\inf_j\nu_j>0\), dominated differentiation gives
\(A_\mu'=-B_\mu\), \(B_\mu'=-2R_\mu\), and hence
\[
 C_\mu'=\frac{A_\mu R_\mu-B_\mu^2}{B_\mu^{3/2}}>0.
\]
The nonnegative sign is spectral Cauchy--Schwarz; equality
would require the spectral mass of \(q\) to lie at a single
eigenvalue, making \(q\) an operator-domain vector and
forcing \(q(a)=0\), a contradiction. Dominated convergence
in the same basis gives \(\mu w_\mu\to q\) in \(L^2\) as
\(\mu\to\infty\), so \(C_\mu\to m\). Therefore the
positive scalar root exists uniquely throughout the active
branch. For this root \(g=cw_\mu/A_\mu\) lies on the unit
ball and saturates both bounds. At \(\mu=0\) the legal
candidate saturates the bound regardless of whether the
ball binds; at \(c=0\) it is zero. Testing the resolvent
equation with \(w_\mu\) gives
\(A_\mu-\mu B_\mu=\norm{Dw_\mu}_2^2>0\).
These facts give \eqref{eq:nc-solution}--\eqref{eq:nc-dual}.
Above threshold an attained minimum cannot saturate the
inactive bound, since its unique unconstrained minimizer
is outside the ball. No finite maximizing multiplier
at the feasibility edge is asserted.
\end{proof}

The resolvent can be evaluated without an eigenfunction expansion.
Let \(t_\mu=\sqrt{b^2+\mu}\) and
\[
 \phi_\mu(x)=\cosh(t_\mu x)
                 -\frac{b}{t_\mu}\sinh(t_\mu x).
\]
It solves the homogeneous differential equation
\((-\partial_x^2+b^2+\mu)\phi_\mu=0\) and the left
Robin condition. Its value at \(a\) is strictly positive
because it is a nonnegative combination of the two
exponentials, with at least one positive coefficient.
The forcing \(q=u|_{(0,a)}\) obeys the left Robin
condition and solves the full-interval eigenfunction
equation in the interior. Consequently
\begin{equation}
 \boxed{w_\mu(x)=
   \frac{u(x)-u(a)\phi_\mu(x)/\phi_\mu(a)}{\lambda_0+\mu}.}
 \label{eq:nc-explicit-resolvent}
\end{equation}
Direct substitution verifies the forcing, left Robin and right
Dirichlet conditions; coercivity gives uniqueness.
At \(\mu=0\), \(\phi_0(x)=e^{-bx}\), so
\(w_0(x)=[u(x)-u(a)e^{b(a-x)}]/\lambda_0\).
Equations~\eqref{eq:nc-resolvent} and
\eqref{eq:nc-explicit-resolvent} reduce the threshold and active
multiplier to scalar integrals and a one-dimensional root,
valid also at \(b=1\).

\subsection{Finite threshold and convergence of optimal profiles}

The discrete problem has the same scalar structure. Put
\[
 K_n=n^2T_k^\mathsf{T}T_k,\quad
 w_{n,\mu}=(K_n+\mu I_k)^{-1}q_n,\quad
 A_{n,\mu}=q_n^\mathsf{T}w_{n,\mu},\quad
 B_{n,\mu}=\norm{w_{n,\mu}}_2^2 .
\]
Writing \(C_{n,\mu}=A_{n,\mu}/\sqrt{B_{n,\mu}}\),
the exact inactive threshold is \(c_{*,n}=C_{n,0}\).
The same positive-form Cauchy--Schwarz inequality proves that
the inactive optimizer is \(cw_{n,0}/A_{n,0}\); if
\(c_{*,n}<c<m_n\) the active optimizer is
\(cw_{n,\mu}/A_{n,\mu}\) with \(C_{n,\mu}=c\), by
the finite spectral version of the preceding proof.
In the latter case the existence of an active interval
implies that \(q_n\) has mass at more than one eigenvalue,
and hence strict monotonicity of \(C_{n,\mu}\).
The discrete scaled costs are given by the same expression
as \eqref{eq:nc-solution} with the discrete coefficients.

For each fixed \(\mu\ge0\), the discrete resolvent is
the unique minimizer of
\[
 E_n(x)+\mu\norm{x}_2^2-2q_n^\mathsf{T}x.
\]
Comparison with zero and uniform coercivity give
\(E_n(x)\le2e^b\norm{q_n}_2\sqrt{E_n(x)}\) at that
minimizer. Thus the energy and vector norm are bounded.
Lemma~\ref{lem:nc-forms}, strong convergence of the
prefix forcing, and recovery for all unconstrained
competitors identify each subsequential limit as the
unique minimizer of
\(\mathcal E_a(g)+\mu\norm{g}_2^2-2\ip{q}{g}\), namely
\(w_\mu\). Strong convergence of the steps yields
\(A_{n,\mu}\to A_\mu\) and \(B_{n,\mu}\to B_\mu\).
In particular \(c_{*,n}\to c_*<m\), and for large \(n\)
the finite active interval is nonempty.
For fixed \(c\in(c_*,m)\), bracket its multiplier
between any two fixed \(\mu\)-values strictly below and
above it; pointwise convergence of \(C_{n,\mu}\) and
strict monotonicity give convergence of the finite root.
For \(c<c_*\) the finite multiplier is eventually zero;
for \(c=c_*\) nonnegativity and the bracket by any fixed
positive \(\mu\) give convergence to zero, without
asserting eventual activity or inactivity at the threshold.

For each fixed interior contrast, compactness and equality
of the limiting optimal costs imply convergence of every
sequence of positive-contrast optimal projected profiles
to the unique \(g_c\), uniformly for the polygons and
strongly in \(L^2\) for the steps (all zero-extended).
Furthermore \(G_n'+b_nU_n\) converges weakly and its norm
converges to \(\norm{Dg_c}_2\) by \eqref{eq:nc-energy}
and \eqref{eq:nc-limit}; therefore it converges strongly.
Since \(b_nU_n\) converges strongly as well, so does \(G_n'\).
This statement concerns the projected vector, not uniqueness
of arbitrary nonlinear physical effects.

\subsection{Comparison of scales and scope}

For fixed \(b,a\) and positive interior \(c\), the exact
minimum is asymptotically \((J/n)\mathcal F_{b,a}(c)\),
with a positive finite coefficient. The exact full-chain
coherence bound of Theorem~\ref{thm:finite} gives the
check \(n\varepsilon_{n,k}/J\ge cns_n\to c\sqrt{\lambda_0}\).
The local frontier is strictly stronger: if \(\lambda_a\)
is the lowest eigenvalue of \(L_a\), zero-extension
embeds its form domain into \(V_1\), preserving Rayleigh
quotients. Equality \(\lambda_a=\lambda_0\) would extend
a normalized minimizing vector into a full-interval
ground mode vanishing on \((a,1)\), impossible.
Thus
\[
 \mathcal F_{b,a}(c)\ge \sqrt{\lambda_a}\,c/m
      >c\sqrt{\lambda_0}\qquad(0<c<m).
\]
The known gap alone therefore cannot determine the proper-prefix
frontier.

In contrast, a unit geometrically truncated vector has
only its final row residual, of magnitude
\[
 r_n^k\sqrt{\frac{1-r_n^2}{1-r_n^{2k}}}
 \sim n^{-1/2}e^{-ba}\sqrt{\frac{2b}{1-e^{-2ba}}}.
\]
Its limiting actual overlap is the positive inner product of
\(q\) with the \(L^2(0,a)\)-normalized \(e^{-bx}\).
For fixed positive contrast below that overlap it can be
scaled legally for large \(n\), but its cost is of order
\(J/\sqrt n\), not the optimal \(J/n\). Above that overlap
it is eventually infeasible. The exact finite maximum
also forces order \(J/\sqrt n\), for the different reason
in \eqref{eq:nc-edge-exact}. The naive substitution of
\(r_n\) into the fixed-field coefficient of
Theorem~\ref{thm:limit} would suggest
\(n\varepsilon/J\to 2bc e^{-ba}\); that exchange of
limits is unjustified and in particular misses the genuine
active branch and the diverging scaled cost at the edge.
Distributed residuals and the terminal trace are essential.

The result removes exponential-in-length protection along this
specified near-critical path at fixed positive interior contrast.
It does not assert uniformity in \(b\), in supports tending
to zero or full-system fraction, or up to the feasibility edge.
The two separate laws \eqref{eq:nc-limit} and
\eqref{eq:nc-endpoint} do not prescribe a general boundary-layer
scaling for moving contrasts near \(m\). The physical model is
unchanged: a single positive prefix-supported effect on the
free open Ising chain with the actual fixed-phase lowest doublet
and full operator-norm defect. No extension to interacting
chains, other support geometries, other boundary fields or
exactly conserving measurement instruments is implied.

\section{Sharp discrete layer below the actual finite maximum}
\label{sec:endpointlayer}

The two regimes of Theorem~\ref{thm:nc} leave open the cost just
below the finite maximum. We resolve a fixed inverse-length
contrast deficit, not a general moving-contrast limit. Keep
\(J>0\), \(b>0\), \(a\in(0,1)\) fixed, with
\(r_n=e^{-b/n}\) and \(k=k_n\), \(k_n/n\to a\).
The physical Hamiltonian, fixed-phase doublet, event contrast
and full commutator norm remain exactly those of
Section~\ref{sec:model}. Put
\[
 q_n=u^{(n)}_{[1,k]},\qquad m_n=\norm{q_n}_2,\qquad p_n=q_n/m_n,
 \qquad m=\norm{u}_{L^2(0,a)} .
\]
Here \(u^{(n)}\) is the actual positive unit least right singular
vector of \(T_n=r_n I_n-S_n\), with singular value \(s_n\);
\(u\) is the positive normalized Robin--Dirichlet mode identified
in \eqref{eq:nc-mode}--\eqref{eq:nc-mode-explicit}. In particular,
\(m_n\to m\in(0,1)\). The scalar \(A\) below denotes a cut
amplitude, distinguished from the Majorana operator \(A(x)\).

\begin{theorem}[Sharp inverse-length endpoint layer]
\label{thm:el-layer}
Fix \(z\ge0\), independently of \(n\), and let
\[
 c_n=m_n-z/n,\qquad
 A=\frac{u(a)}{m}>0,\qquad R=\frac{2z}{m},\qquad
 t=\sqrt{\frac{R}{A^2+R}}\in[0,1).
\]
The contrast is eventually positive and feasible. Then
\begin{equation}
 \boxed{\lim_{n\to\infty}\frac{\sqrt n\,\varepsilon_{n,k_n}(c_n)}{J}
 = F(z)=A\sqrt{\frac{1-t}{1+t}}
 =\frac{A^2}{\sqrt{A^2+R}+\sqrt R}.}
 \label{eq:el-limit}
\end{equation}
In real \(\ell^2(\mathbb N_0)\), the sharp squared coefficient is
\begin{equation}
 F(z)^2=\min_{\norm h_2^2\le R}
 \left[(A-h_0)^2+\sum_{j=1}^\infty(h_j-h_{j-1})^2\right],
 \qquad h_j^*=At^{j+1}.
 \label{eq:el-halfline}
\end{equation}
The displayed minimizer is unique, including \(h^*=0\) at \(z=0\).
For every sequence of exact minimizing projected vectors \(x_n\),
or feasible vectors of positive equality contrast with
\(\sqrt n\norm{T_kx_n}_2\to F(z)\), the reversed deficits
\[
 h_{n,j}=\sqrt n\,(p_{n,k-j}-x_{n,k-j})\quad(0\le j<k),
 \qquad h_{n,j}=0\quad(j\ge k)
\]
converge strongly in \(\ell^2(\mathbb N_0)\) to \(h^*\). In particular
\(\sqrt n\,x_{n,k-j}\to A(1-t^{j+1})\) for each fixed \(j\ge0\).
The large-deficit consequence is sequential:
\begin{equation}
 \lim_{z\to\infty}\sqrt z\,F(z)=
 \frac{u(a)^2}{2\sqrt 2\,m^{3/2}}.
 \label{eq:el-sequential}
\end{equation}
\end{theorem}

\subsection{Exact finite ball and the reversed physical rows}

For clarity, the inherited all-effect reduction is an equality,
not a restriction to a linear ansatz. If \(M\) is any physical
prefix positive contraction, then its parity-odd part
\(O=(M-P_nMP_n)/2\) preserves signed contrast and satisfies
\(\norm O\le1/2\), \(\norm{[H_n,O]}\le\norm{[H_n,M]}\).
In the stationary even ground state \(\omega\), the real
coefficients \(f_j=\omega(\{O,a_j\})/2\) vanish for \(j>k\)
by physical prefix parity. CAR duality gives \(\norm f_2\le1/2\).
The actual relation \(o_n=A(u^{(n)})e_n\) from
Lemma~\ref{lem:finite} yields signed contrast \(2q_n^{\mathsf T}f\).
Stationarity and \eqref{eq:comm} give
\[
 \frac{\omega(\{[H_n,O],b_j\})}{2i}
     =2J(r_nf_j-f_{j+1})\quad(1\le j\le k).
\]
CAR duality bounds the Euclidean norm of these coefficients
by the full operator norm of \([H_n,O]\); the commutator itself
need not be supported on the prefix. Conversely
\(M_x=(\one+A(x))/2\), for the zero-continued real \(x=2f\),
is legal by \(A(x)^2=\norm x_2^2\one\) when \(\norm x_2\le1\);
its signed contrast is \(q_n^{\mathsf T}x\) and its exact defect
is \(J\norm{T_kx}_2\). Complementing an event reverses the sign,
and scaling an excess positive contrast down to the target
does not increase the cost. Thus Theorem~\ref{thm:finite}
and \eqref{eq:nc-finite} give
\begin{equation}
 \frac{\varepsilon_{n,k}(c)}{J}=
 \min_{\substack{x\in\R^k,\ \norm x_2\le1\\q_n^{\mathsf T}x=c}}
     \norm{T_kx}_2,\qquad 0\le c\le m_n .
 \label{eq:el-finite}
\end{equation}
The factor of two in the excitation gap \(2Js_n\) does not
enter the effect cost. The actual maximum \(m_n\) follows
from Cauchy--Schwarz with equality at \(p_n\); at positive
maximum the projected vector is forced to be \(p_n\).
The finite minimum is attained by compactness.

At \(c=c_n\), write \(\delta_n=z/(nm_n)\). The affine constraint
and squared distance identity are
\begin{equation}
 p_n^{\mathsf T}x=1-\delta_n,\qquad
 \norm{x-p_n}_2^2=\norm x_2^2-1+2\delta_n .
 \label{eq:el-ball}
\end{equation}
Under that affine constraint the unit ball is exactly equivalent to
\(n\norm{x-p_n}_2^2\le 2z/m_n\). For large \(n\),
\((1-\delta_n)p_n\) is feasible. In the reversed coordinates
of the theorem, the budget is
\(\norm{h_n}_2^2\le R_n=2z/m_n\to R\); the exact weighted
affine condition is still required and will be imposed in recovery.

Let \(e_0=(1,0,\ldots)\), let \(\Pi_k\) denote projection onto
coordinates \(0,\ldots,k-1\), and let \(L\) be the unilateral
shift \((Lh)_0=0\), \((Lh)_j=h_{j-1}\) for \(j\ge1\).
Define \(B_n\) by reversing the \(k\) entries of
\(\sqrt n T_kp_n\) and extending by zero. Its entries are
\[
 B_{n,0}=r_n\sqrt n\,p_{n,k},\qquad
 B_{n,j}=\sqrt n(r_np_{n,k-j}-p_{n,k-j+1})\quad(1\le j<k).
\]
Uniform polygon convergence in \eqref{eq:nc-mode},
with vertices at \((i-1)/n\), implies
\(\sqrt n\,p_{n,k-j}\to A\) at each fixed \(j\), and
\(\sup_{i\le k}\sqrt n|p_{n,i}|\le C\) for large \(n\).
The nonzero-index rows of \(B_n\) are full-chain rows
of the actual singular vector, so
\[
 \sum_{j=1}^{k-1}|B_{n,j}|^2\le ns_n^2/m_n^2=O(n^{-1}).
\]
Consequently \(B_n\to Ae_0\) strongly, and the exact finite
objective in reversed coordinates is
\begin{equation}
 \sqrt n\norm{T_kx}_2=
 \norm{B_n-\Pi_k(r_n I-L)h_n}_2 .
 \label{eq:el-reversal}
\end{equation}
In particular the shift of the zero extension must not contribute
an artificial row at \(j=k\). The row \(j=0\) corresponds to the
last admitted spin and uses the physical zero amplitude on
the first excluded spin. Since \(r_n-1\to0\), the mass drift
vanishes on bounded layers; the local objective is a discrete
first difference, not the macroscopic differential form.

\subsection{All-effect lower bound and the sharp half-line solution}

For any feasible sequence, extract a subsequence realizing
the liminf of the scaled cost (an infinite liminf is harmless).
The uniform budget permits a further coordinatewise convergent
subsequence \(h_{n,j}\to h_j\) by diagonal extraction.
For every finite set of first coordinates the squared sum
is bounded by \(R\); hence \(h\in\ell^2\) and \(\norm h_2^2\le R\).
For any fixed integer \(N\ge0\), all rows \(0\) through \(N\)
are present eventually because \(k\to\infty\). Dropping the
other nonnegative squared rows in \eqref{eq:el-reversal} gives
\[
 \liminf_n n\norm{T_kx_n}_2^2\ge
 (A-h_0)^2+\sum_{j=1}^N(h_j-h_{j-1})^2.
\]
Sending \(N\to\infty\) yields the lower bound by the half-line
infimum in \eqref{eq:el-halfline}. No localization hypothesis was
made: deficit mass spreading through the bulk or escaping to
the remote end cannot evade this bound. By \eqref{eq:el-finite}
it bounds arbitrary physical effects.

Set \(D=I-L\) on the half-line (distinct from the differential
operator in Section~\ref{sec:nearcritical}) and
\(E(h)=\norm{Ae_0-Dh}_2^2\).
If \(R=0\) then \(h=0\) is forced and \(E=A^2\).
For \(R>0\), set \(\mu=t+t^{-1}-2=(1-t)^2/t>0\).
The identities \(L^*L=I\), \(L^*e_0=0\) give
\(D^*D=2I-L-L^*\), \(D^*e_0=e_0\).
The proposed \(h_j^*=At^{j+1}\) satisfies
\[
 \norm{h^*}_2^2=\frac{A^2t^2}{1-t^2}=R,\qquad
 (D^*D+\mu I)h^*=Ae_0 .
\]
Indeed the boundary row is \((2+\mu)At-At^2=A\);
the interior recurrence is homogeneous. For any real
\(h\in\ell^2\), expanding at \(h^*\) yields
\begin{equation}
 E(h)-E(h^*)=\mu(R-\norm h_2^2)
      +\norm{D(h-h^*)}_2^2+\mu\norm{h-h^*}_2^2 .
 \label{eq:el-certificate}
\end{equation}
On the ball each term is nonnegative, with equality only at
\(h^*\). This proves global uniqueness without any sign or
shape restriction, and shows the budget is saturated.
The residual at every \(j\ge0\) is \(A(1-t)t^j\), giving
\[
 E(h^*)=A^2(1-t)^2\sum_{j=0}^\infty t^{2j}
       =A^2\frac{1-t}{1+t}.
\]
Taking the square root and rationalizing proves the value of the
half-line minimum in \eqref{eq:el-limit}.

\subsection{Exact finite recovery and strong layer convergence}

At \(z=0\), take \(x_n=p_n\). Equation~\eqref{eq:el-reversal}
gives cost coefficient \(A\), attaining the lower bound.
For \(z>0\), fix an integer \(N\ge1\) and \(0<\theta<1\),
and take \(g=\theta\Pi_N h^*\). It has finite support and strict
budget \(\norm g_2^2<R\).
For sufficiently large \(n\) define in physical order
\begin{equation}
 d_{n,i}=-g_{k-i}/\sqrt n,\quad
 \beta_n=-\delta_n-p_n^{\mathsf T}d_n,\quad
 x_n=p_n+d_n+\beta_n p_n .
 \label{eq:el-recovery}
\end{equation}
Then \(p_n^{\mathsf T}x_n=1-\delta_n\) exactly,
so the contrast is exactly \(m_n-z/n\).
The profile bound gives
\(|p_n^{\mathsf T}d_n|\le C\norm g_1/n\), hence
\(\beta_n=O_g(n^{-1})\).
The zero-extended reversed deficit differs from \(g\)
by a vector of norm \(\sqrt n|\beta_n|=o(1)\).
Thus \(n\norm{x_n-p_n}_2^2\to\norm g_2^2<R\);
since \(R_n\to R\), the exact equivalence \eqref{eq:el-ball}
gives \(\norm{x_n}_2<1\) eventually. In particular \(M_{x_n}\)
is a legal physical effect. The strict slack is important:
one cannot simply impose the affine correction on a saturated
limiting layer and assume finite legality.

In \eqref{eq:el-reversal} the shifted deficit converges strongly
to \(Dg\) by boundedness of \(L\), \(r_n\to1\), and
\(\Pi_k\to I\) strongly. Thus
\(\sqrt n\norm{T_kx_n}_2\to\sqrt{E(g)}\).
The limsup of exact minima is at most that value for every
such fixed trial profile. Send \(N\to\infty\) and then
\(\theta\uparrow1\), only after taking the \(n\) limit.
Since \(g\to h^*\) in \(\ell^2\) and \(D\) is bounded,
this matches the lower bound and proves \eqref{eq:el-limit}.
Equivalently, a summable strict-budget geometric trial
\(g_j=A(t')^{j+1}\), \(0<t'<t\), with truncation to \(j<k\)
in \eqref{eq:el-recovery} has the same estimates;
one takes \(t'\uparrow t\) after \(n\to\infty\).

For exact minimizers, or feasible projected sequences attaining
the limiting cost, every subsequence admits a further coordinatewise
convergent subsequence as above. Its limit must attain
\eqref{eq:el-halfline}, so by uniqueness equals \(h^*\).
Therefore every fixed coordinate converges to \(h_j^*\).
Uniform boundedness and density of finite-support tests give
weak convergence in \(\ell^2\).
For \(z>0\), saturation and the exact finite budget give
\[
 R=\norm{h^*}_2^2\le\liminf_n\norm{h_n}_2^2
 \le\limsup_n\norm{h_n}_2^2\le R .
\]
Weak convergence and convergence of norms imply strong
convergence, including control of any originally spread mass.
At \(z=0\), every deficit is zero identically.
Subtracting the fixed-coordinate limits from the limiting
prefix amplitude proves the physical amplitude assertion.
These conclusions concern the equality-contrast projected
vector, not uniqueness of an arbitrary original nonlinear
effect. For effects with excess contrast, sign and scale are
first normalized as in \eqref{eq:el-finite}.

\subsection{Ordered scales and reproducible checks}

The positive coefficient \(F(z)\) reduces at \(z=0\) to
\(u(a)/m\), in agreement with \eqref{eq:nc-endpoint}.
From the rationalized formula,
\(F(z)\sim A^2/(2\sqrt R)\) as \(z\to\infty\), which proves
\eqref{eq:el-sequential}. The geometric width grows as
\(-\log t\sim A^2/(2R)\); this consequence is taken only
after the fixed-\(z\) limit. There is no uniform estimate here
for diverging \(z=z_n\), no joint limit varying \(a,b\), and no
matching theorem to the fixed interior \(J/n\) law.
The deficit is from the true \(m_n\), not from \(m\);
without any aperture convergence rate even finite feasibility
at the latter centering cannot be inferred.

The known Ising gap crossover
\cite[Sec.~IV D, Eqs.~(99)--(106)]{CampostriniPelissettoVicari2014}
gives \(2Js_n\sim2J\sqrt{\lambda_0}/n\) in this convention,
as derived in Section~\ref{sec:nearcritical}.
The direct matrix-element bound
\(\varepsilon_{n,k}(c_n)/J\ge c_ns_n\) only has order \(1/n\);
\eqref{eq:el-limit} instead gives order \(1/\sqrt n\) at
every fixed finite \(z\). This is an effect-support and
positivity constraint, not a new gap law or an interacting-chain
result. No instrument implementation or extra physical resource
is assumed.

Two independent finite-vector diagnostics supplement the proof
(see Section~\ref{sec:reproducibility}).
The first uses a tridiagonal eigensolver and the unit-branch
contrast-loss identity; the second uses the scalar secular mode,
sparse affine resolvents, a dual cost certificate, and separate
small-chain constrained primal solves.
For the geometric target the true zero-extended squared layer
error is
\begin{equation}
 \norm{h_n-h^*}_2^2=
 \sum_{j=0}^{k-1}|h_{n,j}-At^{j+1}|^2+R t^{2k}.
 \label{eq:el-tail}
\end{equation}
The first checker reports only the truncated error; the second
includes the exact tail in \eqref{eq:el-tail}. It is zero at
\(z=0\) but its norm can be about \(0.397\) at smaller tested sizes.
This distinction is numerical only; the proof controls the
full half-line norm. Table~\ref{tab:el-diagnostic} reports
selected values from the independent check at \(n=16384\),
\(k=\lfloor an+\sqrt n/3\rfloor\). Across all 12 parameter
triples at that size the maximum absolute ratio deviation is
\(0.029967\) (rounded up), and the maximum full layer error is
below \(0.061\). These are sampled numerical checks, not
certified error bounds or a convergence rate.

\begin{table}[htbp]
\centering
\caption{Selected endpoint-layer checks from the independent
finite solver. Cost is \(\sqrt n\,\varepsilon/J\); the layer
error includes the tail in \eqref{eq:el-tail}.}
\label{tab:el-diagnostic}
\begin{tabular}{rrrccc}
\toprule
\(b\)&\(a\)&\(z\)&Cost&Cost/\(F(z)\)&Full layer error\\
\midrule
0.5&0.4&0    &1.26532026&0.99436043&0\\
0.5&0.4&0.2  &0.75626968&0.99234012&0.00957917\\
1&0.6&0.2    &0.31588579&0.98890786&0.00705890\\
1&0.6&2      &0.12135065&0.99128422&0.05188103\\
2.5&0.75&0.01&0.14993426&0.98332188&0.00089443\\
2.5&0.75&2   &0.01701334&1.02996604&0.05400520\\
\bottomrule
\end{tabular}
\end{table}

\section{Exact proper-prefix commutant}

\begin{proposition}
\label{prop:commutant}
For \(1\le k<n\), every complex operator \(M\) supported on the first \(k\) physical spins and exactly commuting with \(H_n\) is scalar.
\end{proposition}
\begin{proof}
The commutator on the first \(k+1\) spins, with identity on the remaining sites, decomposes into
\begin{equation}
 [H_n,M]=[H_k,M]\otimes I_{k+1}
            -J[Z_k,M]\otimes Z_{k+1}.
\end{equation}
Independence of the two Pauli coefficients enforces \([Z_k,M]=[H_k,M]=0\). The first identity implies \(M=D\otimes I_k+F\otimes Z_k\). In the second, the coefficient of \(Y_k\) is solely \(2ih F\), from the local transverse field; all other terms have only \(I_k\) or \(Z_k\) on that site. Thus \(F=0\). Reapplying the same argument to the newly reduced support in the full chain descends to zero support. No positivity or doublet assumption was used.
\end{proof}

This statement concerns exact proper-prefix support, not arbitrary conserved full-support operators. At full support the Hamiltonian itself belongs to its commutant; exact conservation nevertheless cannot detect the nonzero energy-gap coherence in \eqref{eq:states}. Nor does Proposition \ref{prop:commutant} by itself imply a quantitative defect law. The quantitative converse comes from the stationary anticommutator contraction.

\section{Relation to strong zero modes and scope}
\label{sec:discussion}

The free-fermion transformation, the boundary-mode localization and the exponentially small opposite-parity gap are established phenomena \cite{Pfeuty1970,Kitaev2001}. The SZM construction in \cite{Fendley2016} treats a stronger spectral-pairing property: a normalized approximate conserved mode changes parity throughout the many-body spectrum, and the interacting XYZ construction is a principal result. The edge-autocorrelation analysis of \cite{Kemp2017} uses an explicit geometric Ising string expansion. None of these facts alone proves an optimality theorem for a positive effect with prescribed ground-doublet event probabilities.

A particularly close comparison is the commutant-algebra formulation of \cite{MoudgalyaMotrunich2026}. In their spin convention and unit-coupling convention, Sec.~III.2.2, Eqs.~(17)--(18), gives the exact operator-norm commutator for the normalized geometric mode, which is the established geometric norm of our preceding comparison. Their modified edge-field bond algebra admits exact commuting modes; Appendix C.2 studies the sum of squared commutators of the individual generators with normalized-trace operator inner product. Its one-Majorana spectrum yields the geometric mode and a uniform band gap. That variational object differs from a bound on the operator norm of a \emph{single total Hamiltonian commutator} at fixed event contrast and positivity. Even where the quadratic single-Majorana forms coincide, a tracial calculation does not generally preserve the ground-state transition matrix element of a nonlinear physical effect.

The additional theorem here is the simultaneous stationary projection \eqref{eq:proj}--\eqref{eq:contraction} and exact finite-system all-effect equality \eqref{eq:convex}. The sharp coefficient and feasibility statements are consequences for this operational constraint. We do not claim novelty for the underlying CAR, the exact solvability of the chain, the geometric mode, the exponential scale, or the small-singular-value prefactor as a spectral fact. The source comparison identifies a distinct mathematical question relative to these works; it is not an exhaustive priority claim.

For the near-critical result, the closest spectral comparison
is the open Ising finite-size scaling of
\cite[Sec.~IV D, Eqs.~(99)--(106)]{CampostriniPelissettoVicari2014}.
At anisotropy \(\gamma=1\) their variable
\(w=L(g-1)\) tends to \(-b\) on our path; their real and
imaginary momentum equations give the same leading gap
\(2J\sqrt{\lambda_0}/n\) in our convention.
The spectral crossover itself is not new. The additional
operational result is the actual prefix-overlap feasibility
limit, the sharp all-effect continuum frontier with a
right Dirichlet trace and an active positivity ball,
exact-contrast recovery at moving support, and the separate
coefficient at the actual finite maximal contrast. These
claims do not follow from the established gap alone.
Theorem~\ref{thm:el-layer} resolves the fixed inverse-length
deficit from the actual finite maximum: the discrete positivity
budget and last physical row give a sharp half-line coefficient
and a unique geometric projected deficit. This is not a new
spectral crossover.

The assumptions are essential to the scope of the result: a finite open free chain, prefix support, the actual fixed-phase lowest doublet, a single positive local effect and a calibrated full operator norm of its energy commutator. The argument neither extends to general interacting chains nor constructs an exactly conserving readout, a battery-assisted implementation, an unrestricted measurement protocol, or a device-independent resource test. In the fixed-field theorem the thermodynamic limit precedes the support limit and both \(r\) and \(c\) are fixed. The separate near-critical theorem takes \(b>0\) fixed and \(k_n/n\to a\in(0,1)\); its rescaled cost convergence is uniform on compact contrast subsets of \([0,m)\) for the specified sequence only. At the limiting maximum \(m\) finite feasibility is not asserted; the scaled cost diverges. The \(J/\sqrt n\) law holds at the actual finite maximum \(m_n\) and for \(m_n-z/n\) with each fixed \(z\ge0\), with the coefficient in \eqref{eq:el-limit}. Centering at \(m\) instead is not justified at scale \(1/n\). The large-\(z\) consequence \eqref{eq:el-sequential} is sequential only; no uniform law for arbitrary paths toward \(m\), joint varying-parameter limit, or joint diverging-\(z\) law is claimed. No statement of uniqueness among original nonlinear optimal effects is necessary.

\section{Reproducibility diagnostics}
\label{sec:reproducibility}

The proofs are analytic. As supplemental finite-dimensional checks, two independently written NumPy scripts construct physical spin matrices. The first checks the spin/Jordan--Wigner Hamiltonian identity, the finite doublet, the stationary projection, its support, positivity and contraction for 36 random complex positive effects (\(n=6,k=3,r=0.2,0.6,0.9\)). It also computes the scaled thermodynamic profile without inverting an ill-conditioned large matrix. The second diagonalizes the two spin parity sectors separately, phase-aligns using \(Z_1\), tests random projectors for all \(1\le k\le n\), checks numerical ranks of proper-support commutator matrices on the full Pauli basis, and tests the full-support endpoint at \(c=0.99\) for \(n=2,3,4\) and \(r=0.15,0.72,0.97\). It uses a distinct random seed.

\begin{table}[htbp]
\centering
\caption{Selected replay values from the original diagnostic at \(c=0.6\): norm of the unconstrained thermodynamic candidate and defect divided by its sharp asymptotic \(Jc(1-r^2)r^k\). Values are rounded as in the script output.}
\begin{tabular}{rrcc}
\toprule
\(r\)&\(k\)&\(\norm{f^*}_2\)&Defect ratio\\
\midrule
0.2&10&0.300000000&1.000000000\\
0.6&10&0.300007446&1.000245785\\
0.6&40&0.300000000&1.000000000\\
0.9&10&0.326468689&1.410078741\\
0.9&40&0.300058763&1.001685432\\
0.9&100&0.300000000&1.000000013\\
\bottomrule
\end{tabular}
\end{table}
The original diagnostic passed all 36 projection cases. The independent diagnostic passed 54 projection checks, 18 proper-support rank tests and 9 full-support endpoint checks. The latter maximum equality error on this replay was \(1.7702853072343316\times10^{-15}\), and no positive defect excess was observed. Numerical tolerances and rank tests do not replace the exact arguments.

Two additional unmodified diagnostics address the near-critical
theorem. The first computes the actual least right singular
vector from the tridiagonal squared singular matrix and compares
the exact finite constrained resolvent costs with scalar
quadratures of the continuum solution, including the marginal
case \(b=1\). It tests both branches at four sizes
\(n=100,400,1600,6400\) for each of three parameter pairs,
checks exact contrast and the norm ball numerically, and
compares the direct residual with the dual expression.
The independent diagnostic uses a piecewise-linear Galerkin
continuum calculation with the Robin boundary contribution
\(-b\) at the left endpoint, rather than the explicit
hyperbolic resolvent formula. It checks three more parameter
pairs at sizes \(n=80,320,1280\) with moving prefixes, the
discrete interpolation identity, and the finite-maximum
coefficient. Six separate small-chain SLSQP optimizations
check the constrained finite cost without the scalar multiplier
algorithm; all report status zero, with cost discrepancies
below \(1.6\times10^{-13}\) in the recorded replay.
All four inherited diagnostics passed. The numerical comparisons
probe selected interior contrasts, not arbitrary edge approaches
or a proved convergence rate.

Two further unmodified scripts, \texttt{check\_t155e\_r01.py} and
\texttt{check\_t155e\_r02.py}, address Theorem~\ref{thm:el-layer}.
Both use the actual finite mode and maximum, three parameter pairs,
four deficits \(z=0,0.01,0.2,2\), and four sizes
\(n=256,1024,4096,16384\), with the shifted aperture specified
in Section~\ref{sec:endpointlayer}. The first checks affine
contrast, the finite ball, stationarity on the active branch
and specific strict-slack recovery vectors. Its layer error
is truncated to the physical prefix. The independent second
script uses the finite secular mode and an affine resolvent
with a norm-root test; it reports 12 forced endpoints,
one inactive and 35 active cases, and checks four additional
small problems with direct constrained primal optimization.
On replay its largest-size maximum ratio deviation is
less than \(0.03\) and its full layer error is less than
\(0.061\), using the exact geometric tail \eqref{eq:el-tail}.
Both scripts ran successfully. Table~\ref{tab:el-diagnostic}
uses the latter full error, not the truncated diagnostic.
All six scripts are supplemental; the comparisons do not
establish uniform convergence or certified finite-size rates.

\section*{Data and code availability}
All six complete executable diagnostics and replay stdout are provided in the accompanying source archive, together with the canonical \LaTeX, the near-critical and endpoint-layer input sections, bibliography and build instructions. The original diagnostic code is preserved byte-for-byte. SHA-256 provenance is provided in the README. The archive contains no private research records or conversation transcripts. All results are deterministic mathematical statements apart from the explicitly seeded supplemental matrix tests.

\section*{AI assistance}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}